\documentclass[12pt]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Uniform equilibrium and convergent play in finite stochastic games},
            pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\calF}{\mathcal F}
\newcommand{\calM}{\mathcal M}
\newcommand{\calX}{\mathcal X}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\avg}{\overline r}
\newcommand{\Law}{\operatorname{Law}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\dev}{\sigma^{i,\tau}}
\title{Uniform equilibrium and convergent play\\in finite stochastic games}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In finite stochastic games with public states and actions, we construct
uniform approximate equilibria whose empirical state--action frequencies
converge almost surely. For $d$ players and $m$ states, at most
$m+dm(m+1)/2$ limiting measures suffice across all starts and accuracies.
At each accuracy one profile bounds a deviator's expected average at all
sufficiently long horizons and the expected upper limit of the averages. We use Yin's
theorem for Borel payoffs and recover recurrent transitions even when
their probabilities tend to zero.

In the Big Match the minimum worst unilateral gain is $1/4$ over any
unbounded set of translates of any probability distribution on dates.
One seven-mode profile has regret at most $1/4$ for every distribution
on dates.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{intro}

Convergence of the expected average payoff tells us little about how
often each action is played. Even when the frequencies converge, a player
who knows the horizon may exploit the time it takes them to settle.

Consider a game with one state. Player 1 can wait or signal. Player 2
chooses whether to pay player 1 zero or one and always earns zero.
Prescribe waiting and paying zero. If the first signal comes at date $t$,
player 2 pays one on the next $t^2$ dates and then pays zero forever,
regardless of further signals. Every unilateral deviation gives the
deviator a limiting average of zero. At horizon $t+t^2$, however, signaling
at $t$ earns player 1 an average of $t/(t+1)$.

Schiffner's uniform equilibrium theorem \cite[Theorem~1.1]{S} supplies
one profile for all sufficiently long horizons and all sufficiently small
discount rates at any prescribed accuracy. Yin's theorem
\cite[Theorem~1]{Y} applies to the lower limit of the averages, or
indeed to any bounded Borel payoff. As the example shows, a profile
that works for the lower limit may fail at arbitrarily long horizons.
We use its incentive constraints to construct a profile that works for
both criteria and controls the frequencies of all state--action pairs.

\subsection{The game and the result}

The players are $I=\{1,\ldots,d\}$ and the state space $S$ has $m$ elements,
where $d,m\ge1$. At state $s$, each player $i$ has a nonempty finite
action set $A_i(s)$. Write $A(s)=\prod_i A_i(s)$ and
$\calX=\{(s,a):s\in S,\ a\in A(s)\}$. At date $t$ the players observe
the public history $(s_1,a_1,\ldots,a_{t-1},s_t)$ and draw their actions
simultaneously and independently conditional on this history. A behavior
strategy specifies the distribution of each such draw. The players observe
the realized action profile $a_t$ and then the next state $s_{t+1}$,
drawn according to $q(\cdot\mid s_t,a_t)$. Player $i$ earns $r_i(s_t,a_t)$.
There is no additional public randomization.

Write $\PP_{s,\sigma}$ for the law of play from $s_1=s$ under a profile
$\sigma$, and $\dev=(\tau_i,\sigma_{-i})$ for a unilateral change. Put
\[
 \mu_n=\frac1n\sum_{t=1}^n\delta_{(s_t,a_t)},\qquad
 \avg_n^i=\langle r_i,\mu_n\rangle,\qquad
 \gamma_n^i(s,\sigma)=\E_{s,\sigma}\avg_n^i .
\]
For a probability measure $\mu$ on $\calX$, let $\mu_S$ be its state
marginal. Write $\Delta(E)$ for the probability distributions on a
finite set $E$ and $\norm{p-q}_{\tv}=\frac12\sum_x|p(x)-q(x)|$ for
total variation distance.

A profile is a uniform $\eps$-equilibrium for average rewards if
\[
 \max_{s,i}\ \sup_{\tau_i}
  \big(\gamma_n^i(s,\dev)-\gamma_n^i(s,\sigma)\big)\le\eps
\]
for all sufficiently large $n$. The cutoff is common to all deviations.
We ask in addition for convergence of $\mu_n$ under $\sigma$ and for a
bound on $\E_{s,\dev}\limsup_n\avg_n^i$.

In general, the limit of $\mu_n$ must be allowed to be random. Suppose
there is just one action at each state and the first transition leads with
equal probabilities to two different absorbing states. Each play spends
asymptotically all its time in one of them. Starting from either absorbing
state selects its own limiting measure with certainty. The theorem
retains this relation between the initial state and the law of the limit
in games with strategic choices.

\Needspace{25\baselineskip}
\begin{theorem}\label{main}
There is a finite set $\calM\subseteq\Delta(\calX)$ with
\begin{equation}\label{size}
 |\calM|\le m+d\,m(m+1)/2
\end{equation}
and, for each $s\in S$, a probability distribution $\Lambda_s$ on $\calM$.
Define
\[
 v_i(s)=\sum_{\mu\in\calM}\Lambda_s(\mu)\langle r_i,\mu\rangle .
\]
For every $\eps>0$ there are a single behavior profile $\sigma$ and an
integer $N$ with the following properties from every $s$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Under $\PP_{s,\sigma}$, the empirical measure $\mu_n$ converges
almost surely to a random element $\mu_\infty$ of $\calM$, and
\[
 \norm{\Law_{s,\sigma}(\mu_\infty)-\Lambda_s}_{\tv}\le\eps .
\]
\item For every player $i$, every behavior strategy $\tau_i$ and every
$n\ge N$,
\begin{align}
 \abs{\gamma_n^i(s,\sigma)-v_i(s)}&\le\eps,
 &\gamma_n^i(s,\dev)&\le v_i(s)+\eps, \label{finite}\\
 \big|\E_{s,\sigma}\langle r_i,\mu_\infty\rangle-v_i(s)\big|&\le\eps,
 &\E_{s,\dev}\!\left[\limsup_{k\to\infty}\avg_k^i\right]
     &\le v_i(s)+\eps. \label{path}
\end{align}
\end{enumerate}
The distributions can be chosen to satisfy
\begin{equation}\label{consistency}
 \Lambda_s(\mu)>0,\quad \mu_S(u)>0
       \quad\Longrightarrow\quad \Lambda_u=\delta_\mu .
\end{equation}
\end{theorem}

The set $\calM$ is fixed before the accuracy is chosen. The probabilities
of its elements under actual play can depend on the accuracy. For example,
a public test can lead to punishment even when every player complies.
The probability of this event can tend to zero while the event continues
to contribute a possible empirical limit. The bound \eqref{size} includes
these limits.

Two distinct measures that receive positive weight in the
target distributions have disjoint state supports by \eqref{consistency}.
There are at most $m$ such measures. If
$P(s,u)=\sum_\mu\Lambda_s(\mu)\mu_S(u)$, then
\begin{equation}\label{projection}
 P^2=P,\qquad Pv_i=v_i .
\end{equation}
Indeed, for every $u$ in the support of a term $\mu$ in row $s$, row $u$
of $P$ is $\mu_S$ and $v_i(u)=\langle r_i,\mu\rangle$. Averaging these
two identities gives \eqref{projection}. This is a property of the target
matrix. At a fixed accuracy, the actual expected limiting frequencies
need only approximate its rows.

The inequalities give regret at most $2\eps$ both for long finite averages
and for every Borel payoff between the lower and upper limits of the
realized averages. On the prescribed paths the two limits coincide.
No convergence is asserted under deviations. The bounds concern deviations
from the initial state, with no requirement of equilibrium after every
history. For a related comparison of long-run criteria in a model where
mixed actions are observable, see Neyman \cite[Theorem~3.1 and
Remark~4.7]{LA}. Here only the actions drawn from the mixtures are observed.

\subsection{The construction}

Suppose that a group of states can sustain a common payoff vector $v$.
If we replace those states by terminals paying $v$, there are fewer states
left to analyze. This reduction requires a plan that works from every
state of the group. It must also give a bound when entry occurs just
before the horizon. We keep the deviation bound in the form
$n(v_i+\eps)+K$ for total rewards. At a random entry time the constant
$K$ is paid just once.

From a lower-limit equilibrium we derive a variant of the alternative
in \cite[Section~3]{J} between perpetual play and a finite plan leading
to terminals. In the first case we allow a finite mixture of occupation
measures. Even at the same state, different components of the mixture
may prescribe different products. On a path avoiding the terminals there
are two kinds of information. State--action frequencies record how to
earn the payoff. The transitions that recur, even with zero frequency,
record how to move between the places where it is earned.
Section~\ref{extract} separates these two roles. Section~\ref{pun} makes
the punishment itself converge in case of a false alarm.
Sections~\ref{implement} and~\ref{finish} put the plans together.
Section~\ref{bigsec} determines the price of allowing a late start in the
Big Match.

\section{Two consequences of a lower-limit equilibrium}\label{extract}

For the proof we scale all rewards into $[0,1]$ by a common positive
affine change. Allow a set $F\subseteq S$ of terminal states. A terminal
$b$ pays $R(b)$ on entry and at every subsequent date, independently of
the actions, and never changes state. At each terminal fix one pure
action profile to be prescribed throughout. The other states are called
live. We can take $F=\varnothing$ in the original game.

For a product $x=\prod_j x_j$ of mixed actions at $s$, extend $q$ and $r$
by expectation. Write $q(s,x)g=\sum_u q(u\mid s,x)g(u)$ for a function
$g$ on $S$. A product is \emph{closed in} $B$ if $q(B\mid s,x)=1$.
A stationary family $x$ on $C$ is \emph{irreducible on} $C$ if all its
products are closed there and the induced transition matrix is irreducible.
With invariant distribution $\pi$ write
\[
 \nu(C,x)(s,a)=\pi(s)x(s)(a)\quad(s\in C),\qquad
 w(C,x)=\langle r,\nu(C,x)\rangle ,
\]
extending $\nu(C,x)$ by zero elsewhere.

\subsection{The payoff from changing one action}

Fix a player $i$. For $\beta>0$ let $u_\beta$ solve
\begin{equation}\label{eq:min}
 (1+\beta)u_\beta(s)=
 \min_{x_{-i}\in\prod_{j\ne i}\Delta(A_j(s))}
 \max_{b\in A_i(s)}
 \big\{\beta r_i(s,b,x_{-i})+q(s,b,x_{-i})u_\beta\big\}.
\end{equation}
The minimum is over products of the opponents' mixed actions. After division by
$1+\beta$ the operator is a contraction preserving $[0,1]^S$. The fixed
point is unique and its graph is semialgebraic by real quantifier
elimination. Indeed, the extrema in \eqref{eq:min} can be expressed by
quantifiers over products of simplices and polynomial inequalities.
The one-variable Puiseux expansion for bounded semialgebraic functions
gives, for some $0<\alpha\le1$ common to all states,
\begin{equation}\label{puis}
 m_i=\lim_{\beta\downarrow0}u_\beta,\qquad
 \norm{u'_\beta}_\infty=O(\beta^{\alpha-1}).
\end{equation}
See \cite[Theorem~1.5 and its derivation]{R} for the algebraic argument
for discounted games and \cite[proof of Lemma~4.3]{LA} for the derivative estimate.
At a terminal $m_i(b)=R_i(b)$. Passing to the limit in the inequality
for a fixed $x_{-i}$ gives
\begin{equation}\label{p}
 m_i(s)\le P_i(s,x),\qquad
 P_i(s,x)=\max_{b\in A_i(s)}q(s,b,x_{-i})m_i .
\end{equation}

We will need both sides of the strategic interpretation of $m_i$.
The first part of the next lemma explains why $P_i$ restricts the play
of an approximate equilibrium. The second allows us to enforce that
restriction when we construct a new profile.

\begin{lemma}\label{min}
For each $a>0$ the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Against any given opponents, player $i$ has a response with
$\E_s\liminf_n\avg_n^i\ge m_i(s)-a$.
\item There is a profile for punishing $i$ whose opponents, against
every strategy of $i$, ensure
\begin{equation}\label{punb}
 \E_s\sum_{t=1}^n r_i(s_t,a_t)\le n(m_i(s)+a)+K_a,\qquad
 \E_s\limsup_n\avg_n^i\le m_i(s)+a .
\end{equation}
Here $K_a$ is finite and independent of the start, the strategy of $i$
and $n$. If everyone follows the profile, $\mu_n$ converges almost surely.
On paths avoiding $F$ its limit belongs, up to a null set, to a set of
at most $|S\setminus F|$ measures fixed independently of $a$ and the start.
\end{enumerate}
\end{lemma}

Section~\ref{pun} proves the lemma using \eqref{eq:min},
\eqref{puis} and the occupation argument below.

Fix $0<\eta<1$. At each live start choose a profile $\rho$ satisfying
\begin{equation}\label{yin}
 L_i=\liminf_n\avg_n^i,\qquad
 \E_{s,\rho^{i,\tau}}L_i\le \E_{s,\rho}L_i+\eta^2
    \quad(i\in I,\ \tau_i\ \text{arbitrary}).
\end{equation}
The existence of $\rho$ in every such game, including each game with
additional terminals, is the only equilibrium existence result we use.
Apply Yin \cite[Theorem~1 and Corollary~1]{Y} with the bounded Borel
payoff $L_i$. Each finite average depends on a finite prefix, so its
pathwise lower limit is measurable. The expectation in \eqref{yin} is
taken \emph{after} this limit. At each date the public tree has a
simultaneous decision node with independent draws from the current
menus, followed by a chance node with law $q$. No extra public lottery
is required. Terminal actions can be fixed since they do not affect
rewards or transitions there. The initial state is public, so we may
combine the profiles chosen at the different roots.

Let $\calF_t$ be the $\sigma$-field of the public history through $s_t$,
before the draw at date $t$. Write $x_t$ for the prescribed product and
$M_t^i=\E_{s,\rho}[L_i\mid\calF_t]$. Then $M_t^i\to L_i$ almost surely.

\begin{lemma}\label{cross}
For each initial state and each player,
\[
 \PP_{s,\rho}\{\exists t\ge1:\ P_i(s_t,x_t)>M_t^i+\eta\}\le2\eta .
\]
\end{lemma}
\begin{proof}
At the first crossing, play an action attaining the maximum in
\eqref{p}. After the action profile and successor are observed, use
Lemma~\ref{min}(i) with error $\eta/2$ against the prescribed continuation.
A finite prefix does not affect $L_i$. The conditional gain at the
crossing is therefore at least $\eta/2$. The first-crossing histories
are countable and disjoint as cylinder events, and have unchanged
probabilities up to the switch. On no crossing the plays coincide.
The claim follows from~\eqref{yin}.
\end{proof}

\subsection{Occupation and communication}\label{paths}

Even at a state visited with positive limiting frequency, a transition
used only on visits numbered $1,2,4,8,\ldots$ has frequency zero.
It may still be the only way back to another state. We need both
the time spent in each state and the possibility of a return.

For example, suppose two players move between two live states. At date
$t$ each independently plays $1$ with probability $1/(t+1)$ and $0$
otherwise. A single $1$ changes the live state, two $1$'s lead to a
terminal, and two zeros leave the state unchanged. With probability
$\prod_{t\ge1}(1-(t+1)^{-2})=1/2$ the terminal is never reached.
On this event the state changes infinitely often almost surely, by
Borel--Cantelli applied to the independent draws continued even after
absorption. Yet every finite-date product risks absorption, and its
limit allows no movement. Holding one player at $0$ gives a nearby
product that permits movement without any risk of absorption.

\begin{lemma}\label{occ}
Under any behavior profile, the following holds almost surely. Let $B$
be the states visited infinitely often and, for $s\in B$, let $K_s$
be the set of accumulation points of $x_t$ along visits to $s$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every product in $K_s$ is closed in $B$. Every accumulation point
of $\mu_n$ is a finite convex combination of measures $\nu(C,x)$ with
$C\subseteq B$ and $x(u)\in K_u$ for $u\in C$.
\item Given any neighborhoods $U_s$ of $K_s$, one can choose at each
$s\in B$ finitely many products in $U_s$ closed in $B$ such that their
positive transition edges together form a strongly connected graph on $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply conditional Borel--Cantelli to departures from each subset of
$S$ and to occurrences of each triple $(s,a,u)$ of state, action
profile and successor. Apply the strong law for bounded martingale
differences to indicators of state--action pairs and of successors.
All these conclusions hold on one event of probability one, so we may
now choose $B$ from the path. There are only finitely many departures
from $B$. Hence
\begin{equation}\label{leaks}
 \sum_{t:s_t\in B}q(B^c\mid s_t,x_t)<\infty ,
\end{equation}
which proves closure by continuity.

Take a subsequence along which $\mu_n\to\mu$. At a state $s$ of positive
limiting frequency, the conditional action frequencies have the same
limit as the averages of $x_t$ along visits, by the martingale law.
The distance from $x_t$ to $K_s$ tends to zero on those visits. Thus
$\mu(s,\cdot)/\mu_S(s)$ belongs to the compact convex hull of $K_s$,
and is a mixture of a finite list of its products. Write $z_{sx}$ for
the mass assigned to product $x$ at $s$, including the factor $\mu_S(s)$.
Visits and entrances differ by at most one. The successor law therefore
gives
\begin{equation}\label{flows}
 \sum_{s,x}z_{sx}=1,\qquad
 \sum_x z_{ux}=\sum_{s,x}z_{sx}q(u\mid s,x),\qquad
 \mu(s,\cdot)=\sum_x z_{sx}x .
\end{equation}

Consider the polytope cut out by nonnegativity and the first two
relations, leaving $\mu$ free. At an extreme point occupying $k$ states,
every positive column stays in those states, by balance. On those columns
the balance rows sum to zero, so their rank together with normalization
is at most $k$. More than $k$ positive entries would allow a nonzero
perturbation of both signs. Hence there is exactly one product at each
occupied state. An invariant distribution gives no mass to transient
states, and two closed classes of positive mass would split the extreme
point. Decompose $z$ into extreme points and use the last relation in
\eqref{flows}. This proves (i).

For (ii) keep the edges traversed infinitely often. A sufficiently late
tail uses only these edges and visits all of $B$ infinitely often, so they
connect $B$ strongly. For such an edge $s\to u$ some $a$ occurs infinitely
often in the triple $(s,a,u)$. Thus $q(u\mid s,a)>0$ and
$\sum_{t:s_t=s}x_t(a)=\infty$. By \eqref{leaks}, on a subsequence of
visits to $s$ we have
\[
 x_t(a)>0,\qquad x_t\to x^*\in K_s,\qquad
 \frac{q(B^c\mid s,x_t)}{x_t(a)}\longrightarrow0 .
\]
We must keep $a$ without introducing an exit through another combination
of its coordinates. Retain in marginal $j$ only
$\supp x_j^*\cup\{a_j\}$ and renormalize. For every retained joint
action $b$, the original probabilities satisfy $x_t(b)\ge c\,x_t(a)$
for some common $c>0$ at all sufficiently late terms. In each coordinate
the two actions agree or the numerator is bounded away from zero.
The ratio above forces $q(B^c\mid s,b)=0$ for every such $b$. The
renormalized products still give positive probability to $a$ and tend to
$x^*$. One late choice per edge proves (ii).
\end{proof}

\subsection{A fixed payoff or a finite plan}

Apply \eqref{yin} along a sequence $\eta\downarrow0$ in a fixed game
with terminals. There are two possibilities after passing to a subsequence.

\paragraph{Survival.}
Suppose that, for each term of the subsequence, some live start has
probability greater than $2d\eta$ of avoiding $F$ forever. By
Lemma~\ref{cross} we can choose a path avoiding $F$ with no crossing
for any player, satisfying Lemma~\ref{occ} and $M_t^i\to L_i$ for all $i$.
For the moment fix one such path. Write $\ell_i$ for its lower averages
and take a single accumulation point $\mu$ of $\mu_n$. Then
\begin{equation}\label{bounds}
 \langle r_i,\mu\rangle\ge\ell_i,\qquad
 P_i(s,x)\le\ell_i+\eta\quad(s\in B,\ x\in K_s).
\end{equation}
The second inequality follows by taking limits along visits to $s$.
The first is useful precisely because the different lower averages need
not be attained along a common subsequence.

By Lemma~\ref{occ}(i) and Carath\'eodory's theorem in $\R^d$, the
vector $\langle r,\mu\rangle$ is a mixture of at most $d+1$ rewards
$w(C,x)$ satisfying the second inequality in \eqref{bounds} on their
classes. For movement between states, Lemma~\ref{occ}(ii) and continuity
give products closed in $B$ whose edges connect $B$ strongly, with
$P_i(s,x)\le\langle r_i,\mu\rangle+2\eta$.

Now vary the path along the sequence. Pass to a subsequence on which
$B$ and the list of state sets $C$ are fixed, the reward vectors converge
to $v^B$, and all weights, stationary products and invariant distributions
in the mixtures converge. Invariance passes to the limit. Irreducibility
can be lost, so decompose each limiting invariant distribution over its
closed irreducible classes, discarding zero weights. This last step can
increase the number of terms. Only the payoff vector had to be preserved
in the earlier reduction to $d+1$ terms. We have obtained
a nonempty $B\subseteq S\setminus F$ and a \emph{fixed} measure
\begin{equation}\label{mixture}
 \mu^B=\sum_{j=1}^h\theta_j\nu(C_j,x^j),\qquad
 \theta_j>0,\quad \sum_j\theta_j=1,\qquad
 \langle r,\mu^B\rangle=v^B .
\end{equation}
Every $C_j$ is contained in $B$ and
$P_i(u,x^j(u))\le v_i^B$ for $u\in C_j$. For each $\delta>0$, take
the connecting products from a sufficiently late term of the subsequence.
They are closed in $B$ and still connect it strongly. Thus every
product used either for movement or within a class satisfies
\begin{equation}\label{travel}
 m_i(u)\le P_i(u,x)\le v_i^B+\delta \qquad (i\in I).
\end{equation}
We keep the products for movement at positive tolerance. Their limits
could lose exactly the edges we need. In particular $m_i(u)\le v_i^B$
on all of $B$, including states outside the classes in \eqref{mixture}.

\paragraph{Absorption.}\label{rare}
Otherwise, along a sequence $\eta\downarrow0$ the probability of avoiding
$F$ forever is at most $2d\eta$ from every live start. Choose a finite
$T=T(\eta)$ so that
\begin{equation}\label{leaf}
 \PP_{s,\rho}(s_{T+1}\notin F)\le p_\eta=(2d+1)\eta
\end{equation}
for all $s$. This follows by continuity from above and finiteness of $S$.
Pass to a subsequence so that the probabilities of $s_{T+1}=b$, $b\in F$,
converge for every start to numbers $\lambda_s(b)$. They sum to one by
\eqref{leaf}. In particular, with $u_i^\eta(s)=\E_{s,\rho}L_i$,
\begin{equation}\label{utarget}
 u_i^\eta(s)\longrightarrow v_i(s)=\sum_{b\in F}\lambda_s(b)R_i(b),
\end{equation}
since $L_i=R_i(b)$ on $\{s_{T+1}=b\}$.

A deviation can make the probability in \eqref{leaf} large. What we can
bound under that deviation is the expected value of the state at the
leaf. For every change of strategy through date $T$,
\begin{equation}\label{credit}
 \E_{s,\rho^{i,\tau}}m_i(s_{T+1})\le u_i^\eta(s)+\eta^2+\eta .
\end{equation}
At each live leaf extend the change by a response from Lemma~\ref{min}(i)
at accuracy $\eta$ against the original continuation. Terminal leaves
already pay their value. The lower average ignores the first $T$ rewards,
so \eqref{yin} gives \eqref{credit}.

\section{Convergence during punishment}\label{pun}

We prove Lemma~\ref{min}. The opponents first need a strategy that bounds
what player $i$ can earn. We then specify how $i$ should act when the
punishment follows a false alarm. This second step will let us replace
an adaptive strategy by a stationary one on the paths that matter for
convergence.

\subsection{A varying discount}

We adapt the varying-discount argument of Mertens and Neyman \cite{MN}.
Related constructions appear in \cite[Section~2]{J} and
\cite[Lemma~4.3 and Remark~4.4]{LA}.\footnote{Two unpublished manuscripts
also inform the choice of discount and the switch of continuation,
\emph{Public actions and hidden type changes in stochastic games with one
informed player} (Section~7) and \emph{One-sided information and arbitrary
finite public dynamics} (the change of continuation), both dated
20 December 2026. All estimates used here are proved below.}
For a pure action $b$ and a product $y$ of the opponents' mixed actions put
\[
 F_\beta(s,b,y)=\beta r_i(s,b,y)+q(s,b,y)u_\beta .
\]
Let $y^*$ minimize the maximum in \eqref{eq:min}, and let $b^*(y)$
maximize $F_\beta(s,\cdot,y)$. Then for every $b,y$,
\[
 F_\beta(s,b,y^*)\le (1+\beta)u_\beta(s)
                    \le F_\beta(s,b^*(y),y).
\]
The opponents use $y^*$ to obtain the upper bound. For the response to
given opponents, player $i$ uses $b^*(y)$, where $y$ is determined by
their strategies and the public history before the draw. These choices
can be made separately at the countably many histories. We never
interchange the minimum and maximum.

In the first case set $(R_t,U_\beta)=(r_i(s_t,a_t),u_\beta)$, and
in the second set $(R_t,U_\beta)=(1-r_i(s_t,a_t),1-u_\beta)$.
Writing $\E_t=\E[\,\cdot\mid\calF_t]$, both inequalities now give
\begin{equation}\label{drift}
 \E_t[U_\beta(s_{t+1})-U_\beta(s_t)]
      \le \beta\big(U_\beta(s_t)-\E_t R_t\big).
\end{equation}
The inequality holds also for a positive $\calF_t$-measurable choice
of $\beta$ made before the actions.

Fix $0<\xi<1$. Choose $p>1$ with $p(1-\alpha)<1$ for the exponent in
\eqref{puis}. For a large constant $D$ let
\[
 b(z)=(D+z)^{-p},\qquad J(z)=\int_z^\infty b(y)\,dy \qquad(z\ge0).
\]
Start with $Z_1=0$ and put $\beta_t=b(Z_t)$, $U_t=U_{\beta_t}(s_t)$.
Update the public variable $Z_t$ by
\[
 Z_{t+1}=\max\{0,Z_t+U_t-R_t+\xi\},\qquad
 Z_{t+1}-Z_t=U_t-R_t+\xi+D_t ,
\]
where $D_t\ge0$ is the correction at zero. The increments have absolute
value at most two. The choice of $J$ makes its first-order change
$-\beta_t(Z_{t+1}-Z_t)$, which cancels the reward term in \eqref{drift}.

More precisely, set $Y_t=U_t+J(Z_t)$ and write $U_0=\lim_{\beta\downarrow0}
U_\beta$. Choose $D$ large enough that $J(0)\le\xi/2$ and
$\norm{U_\beta-U_0}_\infty\le\xi/2$ for $0<\beta\le b(0)$.
By \eqref{puis} and the chain rule, changing the parameter at the next
state costs at most $O((D+Z_t)^{-1-p\alpha})$. Taylor's formula for $J$
gives an error $O((D+Z_t)^{-1-p})$. Dividing by $\beta_t$, both bounds
tend uniformly to zero as $D$ increases, by the choice of $p$. Taking
their sum at most $\xi\beta_t/2$ yields
\begin{equation}\label{super}
 \E_t[Y_{t+1}-Y_t]\le-\beta_t(\xi/2+\E_t D_t).
\end{equation}
Thus $Y_t$ is a bounded nonnegative supermartingale with limit $Y_\infty$.
Summation gives $\sum_t\E\beta_t<\infty$ and
$\sum_t\E(\beta_tD_t)\le Y_1$. Since $D_t>0$ requires $Z_t\le2$,
\[
 \sum_t\E D_t\le C_\xi:=(1+\xi)/b(2).
\]
Since $\sum_t\beta_t<\infty$ almost surely, $\beta_t\to0$ and hence
$Z_t\to\infty$, although the counter can decrease. Now $J(Z_t)\to0$
and $\norm{U_{\beta_t}-U_0}_\infty\to0$, so $U_0(s_t)\to Y_\infty$.

Summing the update from $Z_1=0$ and using $Z_{n+1}\ge0$ gives
\[
 \sum_{t=1}^n R_t\le\sum_{t=1}^n Y_t+n\xi+\sum_{t=1}^n D_t .
\]
Since $Y_1\le U_0(s)+\xi$ and $\sum_tD_t<\infty$ almost surely, we have
\begin{align}
 \E_s\sum_{t=1}^n R_t&\le n(U_0(s)+2\xi)+C_\xi,\label{adaptive}\\
 \limsup_n\frac1n\sum_{t=1}^n R_t&\le Y_\infty+\xi
       \quad\text{almost surely},\qquad \E_sY_\infty\le Y_1 .\label{adaptivepath}
\end{align}
For $R_t=1-r_i(s_t,a_t)$ this proves Lemma~\ref{min}(i) by taking
$2\xi\le a$. For $R_t=r_i(s_t,a_t)$ call the opponents' rule the
\emph{adaptive punishment}.

\subsection{A stationary continuation independent of the error}

Fix once and for all a pure stationary action $f(s)$ of player $i$,
agreeing with the prescribed action at terminals. Throughout the construction we use the fixed actions at terminals.
There every choice of opponents minimizes in \eqref{eq:min}.
Run the adaptive punishment against $f$. Since $m_i(s_t)\to Y_\infty$, all infinitely
visited states on a typical path have the same value $\ell=Y_\infty$.
Every limiting product $x$ at such a state $u$ has $x_i=f(u)$, with
pure actions identified with point masses. By optimality in
\eqref{eq:min} and $\beta_t\to0$, it satisfies $P_i(u,x)\le\ell$.

Let $G_\xi$ be the union of all irreducible classes $C$ with stationary
products $x$ for which, for some $\ell$,
\begin{equation}\label{class}
 \begin{gathered}
 m_i(u)=\ell,\quad x_i(u)=f(u),\quad P_i(u,x(u))\le\ell
          \quad(u\in C),\\
 w_i(C,x)\le\ell+\xi .
 \end{gathered}
\end{equation}
The adaptive punishment against $f$ hits $G_\xi$ almost surely from every
start. Indeed, apply Lemma~\ref{occ}(i) to any accumulation point of
$\mu_n$ on the path above. Its $i$-reward is at most $\ell+\xi$ by
\eqref{adaptivepath}. At least one class in its decomposition has
$i$-reward at most this large, and all its states occur infinitely often.

The sets $G_\xi$ decrease as $\xi$ decreases. Since $S$ is finite they
equal a fixed set $G$ for all sufficiently small $\xi$. Fix $s\in G$.
Along some sequence $\xi\downarrow0$ a single set $C$ containing $s$
witnesses \eqref{class}. Take limits of its products and invariant
distributions along a subsequence, say $y$ and $\pi$. The distribution
$\pi$ is invariant for $y$, with $i$-reward at most $\ell=m_i(s)$.
Decomposing $\pi$ gives a closed irreducible class $D'\subseteq C$ of
$y$ with $\pi(D')>0$ and mean $w_i\le\ell$.

The state $s$ may have disappeared from the support of $\pi$. On
$C\setminus D'$ use any one of the original witnessing families on $C$,
and on $D'$ use $y$. This stationary family, denoted by $z$, reaches
$D'$ in finite mean time from every state of $C$ by irreducibility of
the original family. It preserves all three statewise conditions in
\eqref{class}. Choose one such continuation for each entry state $s$,
using the fixed actions at singleton terminals. The players remember
the first entry and keep that choice on later visits to $G$, even when
the witnessing sets overlap. Each continuation has just one recurrent class, with empirical measure $\nu(D',y)$.
The list of measures is now fixed. A class containing a terminal can
only be that singleton, so at most $|S\setminus F|$ entries in the list
are needed on paths avoiding $F$.

\subsection{The first departure from the prescribed action}

Prescribe $f$ to $i$. The opponents use the adaptive punishment up to
entry into $G$, then commit to the stationary continuation selected
at entry. If $i$ first plays an action different from $f$ in either
part, start the adaptive punishment afresh at the next state and use it
forever. This restart takes priority over simultaneous entry into $G$.
Under compliance the restart never occurs, so the almost sure hitting
property and the finite Markov chain law give the required convergence.

First consider play starting in a selected stationary continuation.
There is a bounded function $h$ on its set $C$ satisfying
\[
 r_i(u,z(u))-w_i=h(u)-q(u,z(u))h .
\]
On $D'$ this is the Poisson equation for an irreducible finite chain,
solvable because the left side has invariant mean zero. Extend the
solution to the other states by taking the expected sum of the centered
rewards until hitting $D'$ plus the expected boundary value there.

Write $\tau$ for the first date on which $i$ plays an action other
than $f(s_t)$, with $\tau=\infty$ if there is none. Extend $h$ outside
$C$ by any value in its range. The event $\{\tau>t\}$ includes the
current draw and need not belong to $\calF_t$. Conditional on the past
and on $i$ matching $f$ now, the opponents still draw their prescribed
marginals. The Poisson equation therefore gives
\[
 \E_t\!\left[\mathbf 1_{\{\tau>t\}}
 \big(r_i(s_t,a_t)-w_i-h(s_t)+h(s_{t+1})\big)\right]=0 ,
\]
also when the matching probability is zero. With $L=\min(n,\tau-1)$,
summation yields
\[
 \E_s\sum_{t=1}^L r_i(s_t,a_t)
 = w_i\E_s L+\E_s[h(s_1)-h(s_{L+1})]
 \le \ell\,\E_s L+\osc h ,
\]
where $\osc h=\max h-\min h$. The first different action costs at most
one. On $\{\tau=t\}$, conditioning on $\calF_t$ and $i$'s action gives
$\E[m_i(s_{t+1})\mid\calF_t,a_t^i]\le\ell$ by \eqref{class}, where
$a_t^i$ denotes that action. For the remaining stages apply \eqref{adaptive}.
The total is bounded in expectation by $n(\ell+2\xi)+K$, where one $K$
suffices for the finite list. The expected upper average is at most
$\ell+2\xi$ as well. On a finite switch the prefix disappears and
\eqref{adaptivepath} applies after the restart. On no switch the
stationary strong law holds by coupling until the first different action.

It remains to account for the initial adaptive stages. Let $T$ be their
number, ending just before entry or just after a different action,
whichever comes first. Put $H=T+1$. Coupling with play against $f$ until
the first difference shows $T<\infty$ almost surely even under deviation.
Here $H$ is a stopping time for $(\calF_t)$, with $H=1$ if the start
lies in $G$. The stopped process $Y_{t\wedge H}$ uses the old adaptive
parameter through $s_H$, including the transition caused by a different
action when that action ends the adaptive phase. In particular
\[
 m_i(s_H)\le Y_H+\xi/2,\qquad
 \E_sY_{t\wedge H}\le Y_1,\qquad \E_sY_H\le Y_1 .
\]
The last inequality follows by bounded convergence.

This time the indicator $\mathbf 1_{\{t<H\}}$ is $\calF_t$-measurable.
Multiplying \eqref{super} by it and summing gives
\[
 b(2)\,\E_s\sum_{t=1}^{n\wedge T}D_t
 \le \E_s\sum_{t=1}^{n\wedge T}\beta_t D_t\le Y_1 .
\]
Sum the update for the first $n\wedge T$ stages. Conditional on the
history at $H$, the remaining $(n-T)^+$ stages have expected reward
at most $(n-T)^+(m_i(s_H)+2\xi)+K$, whether they use the stationary
continuation or a fresh adaptive punishment. The pathwise identity
\[
 \sum_{t=1}^{n\wedge T}Y_t+(n-T)^+Y_H=\sum_{t=1}^nY_{t\wedge H}
\]
combines the two bounds without a moment assumption on $T$. We obtain
\[
 \E_s\sum_{t=1}^n r_i(s_t,a_t)
 \le \sum_{t=1}^n\E_sY_{t\wedge H}+\tfrac52 n\xi+C_\xi+K
 \le n\big(m_i(s)+\tfrac72\xi\big)+C_\xi+K .
\]
For the upper average only the continuation matters. Its expectation
is at most $\E_sY_H+5\xi/2\le m_i(s)+7\xi/2$. Taking $\xi$ small enough
that $G_\xi=G$ and $7\xi/2\le a$ proves Lemma~\ref{min}.

\section{Play on a recurrent set}\label{implement}

We now implement \eqref{mixture} from every state of $B$. There are
two separate tasks. The time spent moving between classes must have
zero limiting frequency. A player who changes the speed of movement
must still face a bound on the gain at each horizon.

\subsection{Growing blocks}

We use the travel and block construction of \cite[Section~16]{J}.
Fix $0<\delta<1$ and choose the connecting products in \eqref{travel}.
Choose one target state in each $C_j$. To reach a target, at each
other state use a product with a positive edge along a shortest path
to the target. There is a common positive lower bound on the chance
of reaching any specified target in the next $|B|$ steps, uniformly
over current states. The expected travel time is therefore bounded by
a constant depending on $\delta$.

In cycle $k=1,2,\ldots$, visit the targets in order. At target $j$
play $x^j$ for $\lfloor k\theta_j\rfloor$ stages, skipping empty blocks.
Then proceed to the next target. Call this the reference profile on $B$.
There is no random choice of a class. By the end of cycle $K$ the
number of stages assigned to $j$ is
\[
 N_j(K)=\theta_j K(K+1)/2+O(K).
\]
If $V_K$ counts all travel through cycle $K$, then $\E V_K=O_\delta(K)$.
Markov's inequality gives
$\sum_{b\ge1}\PP(V_{2^b}>\zeta 4^b)<\infty$ for each $\zeta>0$.
By Borel--Cantelli and monotonicity, $V_K=o(K^2)$ almost surely.

For any indicator $g$ of a state--action pair, solve the Poisson equation
on each $C_j$ with centered mean $\langle g,\nu(C_j,x^j)\rangle$.
During a block the difference between $g(s_t,a_t)$ and this mean is
a telescoping difference $h_j(s_t)-h_j(s_{t+1})$ plus a bounded
martingale difference. Use zero martingale increments during travel.
The strong law makes the martingale sum $o(n)$ through date $n$.
Up to cycle $K$ the boundary terms are $O(K)$, and one unfinished
cycle contributes at most $K+1+V_{K+1}$ further stages. Consequently
\begin{equation}\label{realize}
 \mu_n\longrightarrow\mu^B\quad\text{almost surely from every }s\in B .
\end{equation}
The increasing block lengths give the same measure at every
choice of $\delta$, even though travel may become slower as $\delta$
decreases.

\subsection{Assigning responsibility at a public alarm}

We will interrupt the reference play if an average becomes too high.
The test need not tell us who caused the excess. The following
lemma is the single-deviator case of Atashbar
\cite[Theorem~1(a),(c) and Proposition~3]{Ata}. We give the likelihood
argument of Schiffner \cite[Lemma~3.5]{S} for a public stopping time,
including the draws of Nature. See also Alon et al.\ \cite{AGHSS}.

\begin{lemma}\label{id}
Fix an initial state, a reference profile and a public rule that stops at a finite
history with probability $p$ and otherwise runs forever. A deterministic
rule can assign a player to each stopping history so that under any
unilateral deviation by $i$,
\[
 \PP\{\text{the rule stops and assigns a player other than }i\}
       \le\sqrt{(d-1)p}.
\]
\end{lemma}
\begin{proof}
For the computation only, expose simultaneous actions in a fixed order,
then the draw of Nature. At a stopping history containing a first draw
of zero prescribed probability, name its owner, choosing any player
if the owner is Nature. Under a unilateral deviation only the deviator
can make an unsupported draw with positive probability.
If $p=0$, this covers every stopping history that matters.

For $p>0$, let $f(h)$ be the conditional probability of eventual stopping
under the reference profile at a supported prefix $h$. Give each player
and Nature an account initially equal to one. At a draw from $h$ to $h'$
multiply its owner's account by $f(h')/f(h)$, taking a factor of one if
$f(h)=0$. Freeze all accounts at stopping or just before an unsupported
draw. At a supported stop the product telescopes to $1/p$. Name a player
with largest player account, breaking ties in a fixed order.

Under a change by $i$, let $A$ be the product of all accounts except
$i$'s, including Nature's, and $D$ the sum of the other players' accounts,
excluding Nature's. Both are nonnegative martingales. They do not change
at $i$'s draws, and each other draw has a factor of conditional mean one
by independence and the definition of $f$. At a wrongly assigned supported
stop, $i$'s account is at most $D$, hence $AD\ge1/p$. By any finite cutoff
the probability of such a stop is at most
$\sqrt p\,\E\sqrt{AD}\le\sqrt{p\,\E A\,\E D}=\sqrt{(d-1)p}$.
Let the cutoff tend to infinity.
\end{proof}

\subsection{One test for all horizons}

Start the clock on entry to $B$. By \eqref{realize}, choose $K$ large
enough that the reference probability of
\[
 \{\avg_k^j>v_j^B+2\delta\ \text{for some }j\in I,\ k\ge K\}
\]
is at most $p=\delta^2/d$ from every start in $B$. Stop at the first
such excess or at the first action outside the prescribed support,
whichever comes first. An unsupported action takes priority and names
its owner, using a fixed order for ties. Use Lemma~\ref{id} with
the actual reference alarm probability $p_s\le p$ for each start $s$.
The rule at a supported stop is the one in that lemma. From the next state
punish the named player by Lemma~\ref{min}(ii) at accuracy $\delta$.
Choose the same punishment for each name across all stopping histories,
starting its clock afresh.

Under compliance the probability of an alarm is at most $p$. Up to the
alarm we can couple the play with the reference profile. With no alarm
the limit is $\mu^B$ almost surely, and after a false alarm the punishment
has a limit in its fixed list or at a terminal. In particular
\begin{equation}\label{bloclaw}
 \PP_{s,\sigma}\{\mu_\infty\ne\mu^B\}\le p\qquad (s\in B).
\end{equation}

Now let $i$ deviate. Write $\kappa$ for the alarm date, with
$\kappa=\infty$ if there is none, and $J=\min(n,\kappa-1)$.
The reward on the first $J$ dates is at most
$J(v_i^B+2\delta)+K$ on every path. The alarm date costs at most one.
At a supported alarm the successor stays in $B$, so $m_i$ there is at
most $v_i^B$. At an unsupported action the deviator is identified, but
the successor may leave $B$. Let $A_t$ be the event that there was no
earlier alarm and $i$ draws outside the prescribed support at $t$.
This event is determined by the past and $i$'s current action.
Given these, the rivals still draw their prescribed marginals.
The conditional expected next $m_i$ is at most $v_i^B+\delta$ by
\eqref{travel}, with the stronger bound $v_i^B$ within a class by
the inequality following~\eqref{mixture}.
Write $L_n=(n-\kappa)^+$, zero if there is no alarm.
On $A_t$ we have $\kappa=t$, so
\[
 \E_{s,\dev}\big[\mathbf 1_{A_t} L_n m_i(s_{t+1})\big]
 \le (v_i^B+\delta)(n-t)^+\,\PP_{s,\dev}(A_t).
\]
Conditioning further on the rivals' current actions could invalidate
the bound on the successor.

Let $W$ be the event that an alarm names someone other than $i$.
The other players follow the reference rule up to the alarm, so
Lemma~\ref{id} gives
$\PP_{s,\dev}(W)\le\sqrt{(d-1)p_s}\le\delta$.
Apply \eqref{punb} after each correctly assigned alarm and use the
unit bound on stage rewards on $W$. Summing over alarm dates gives
\[
 \E_{s,\dev}\!\left[\sum_{\kappa<t\le n} r_i(s_t,a_t)\right]
 \le (v_i^B+2\delta)\E_{s,\dev}L_n+K_\delta+n\PP_{s,\dev}(W).
\]
Together with $J+L_n\le n$, this gives the first of the two bounds
\begin{align}
 \E_{s,\dev}\sum_{t=1}^n r_i(s_t,a_t)
   &\le n(v_i^B+3\delta)+K+1+K_\delta,\label{monitor}\\
 \E_{s,\dev}\limsup_n\avg_n^i&\le v_i^B+3\delta .\label{monlim}
\end{align}
For the second inequality, on no alarm the test itself bounds the upper
average by $v_i^B+2\delta$. On a finite alarm the prefix disappears.
The contribution of those paths to the expectation is at most
$(v_i^B+2\delta)\PP_{s,\dev}(\kappa<\infty)+\PP_{s,\dev}(W)$ by the same
conditioning. Neither estimate requires a tail bound on the alarm time.

\section{Substitution at the first entrance}\label{finish}

\begin{proof}[Proof of Theorem~\ref{main}]
We prove a version with terminals by induction on the number $k$ of live
states. For a terminal $b$ let $e_b$ be the point mass at its state and
fixed action profile. Include all $e_b$ in $\calM$, with
$\Lambda_b=\delta_{e_b}$. Every other measure in $\calM$ gives zero mass
to terminal states. The number of these other measures will be at most
\[
 H(k)=k+d\,k(k+1)/2 .
\]
We require \eqref{consistency} and the following estimates at each
tolerance $a>0$. Under compliance there is almost sure convergence to an
element of the fixed set $\calM$ with
$\norm{\Law_{s,\sigma}(\mu_\infty)-\Lambda_s}_{\tv}\le a$. For deviations
we require, with $v_i$ defined from $\Lambda_s$ as in the theorem,
\begin{equation}\label{ind}
 \E_{s,\dev}\sum_{t=1}^n r_i(s_t,a_t)\le n(v_i(s)+a)+C_a,\qquad
 \E_{s,\dev}\limsup_n\avg_n^i\le v_i(s)+a .
\end{equation}
A single finite $C_a$ must work for every $n$, start, player and deviation.
For $k=0$ the prescribed terminal actions suffice.

\paragraph{The finite plan.}
In the absorption case of Section~\ref{extract}, let
$\Lambda_s=\sum_{b\in F}\lambda_s(b)\delta_{e_b}$. This satisfies
\eqref{consistency}, with rewards \eqref{utarget}. Use $\rho$ through
date $T$. Mark the live leaves at $T+1$ and apply Lemma~\ref{id}
from each start. At each marked leaf start the punishment of the named player
with accuracy $\eta$. At terminals use the fixed actions.

The law of the limit assigns at least $\PP_{s,\rho}(s_{T+1}=b)$ to
$e_b$. The remaining mass after accounting for these probabilities is
at most $p_\eta$ by \eqref{leaf}. Thus this law converges in total
variation to $\Lambda_s$ along the chosen subsequence, simultaneously
for all starts. The possible nonterminal limits belong to the fixed
punishment lists, at most $dk$ measures altogether.

For a deviation by $i$, the expected $m_i$ at the leaf is bounded by
\eqref{credit}. The continuation costs at most an additional $\eta$
per stage plus the constant in \eqref{punb} when $i$ is named, and a
wrong name has probability at most $\sqrt{(d-1)p_\eta}$. Consequently,
putting $b_\eta=\eta^2+2\eta+\sqrt{(d-1)p_\eta}$, we have
\begin{align*}
 \E_{s,\dev}\sum_{t=1}^n r_i(s_t,a_t)
    &\le n\big(u_i^\eta(s)+b_\eta\big)+T+K_\eta,\\
 \E_{s,\dev}\limsup_n\avg_n^i&\le u_i^\eta(s)+b_\eta .
\end{align*}
The term $T$ covers even horizons ending before truncation. Choose one
sufficiently late term using \eqref{utarget} and $b_\eta\to0$ to obtain
\eqref{ind} and the required total variation bound.

\paragraph{The recurrent set.}
In the survival case we use the substitution of \cite[Section~16]{J}.
Turn every $u\in B$ into a terminal paying $v^B$ from the date of entry. The payoff \eqref{mixture} was fixed before
$\delta$ was chosen, so this is a single reduced game. Use bars for its
objects. By induction, it has a set $\overline{\calM}$ and distributions
$\overline\Lambda_s$. Define a map $\Phi$ on $\overline{\calM}$ by
\[
 \Phi(e_u)=\mu^B\quad(u\in B),\qquad
 \Phi(\mu)=\mu\quad\text{for all other measures}.
\]
In the original game give $\Lambda_s$ the law of $\Phi(\mu)$ for
$\mu$ drawn from $\overline\Lambda_s$. This preserves the target payoffs
because each replaced atom paid $v^B$. It also preserves
\eqref{consistency}. Indeed, $\Lambda_u=\delta_{\mu^B}$ on $B$ and all
unchanged measures give zero mass to $B$.

Take the image of $\overline{\calM}$ and adjoin the nonterminal
punishment lists for the original game. These include every possible
additional limit in \eqref{bloclaw}. The number of nonterminal measures
is at most
\begin{equation}\label{count}
 H(k-|B|)+1+dk\le H(k-1)+1+dk=H(k).
\end{equation}
This accounts for all starts together.

Use the reduced profile at tolerance $a/2$ until first entry into $B$.
On entry begin the plan of Section~\ref{implement} immediately, with
$\delta$ so small that $3\delta\le a/2$ and $\delta^2/d\le a/2$.
The switch is permanent. Even if a punishment later leaves $B$, the
reduced profile is never resumed. Couple the two plays until entry. Under compliance, if entry never occurs,
the empirical limits agree. If entry occurs, the reduced limit is $e_u$
for the state $u$ of entry, and \eqref{bloclaw} bounds the conditional
chance of a limit different from $\Phi(e_u)$ by $\delta^2/d$. This gives
almost sure convergence and the total variation bound by coupling and
the triangle inequality.

For a deviation in the original game, copy it in the reduced game up
to entry. Conditional on any first-entry history, the continuation is
an admissible deviation against the restarted plan. At entry on date
$t\le n$ there remain $j=n-t+1$ dates, including that date.
By \eqref{monitor}, replacing the $j$ terminal payments increases the
conditional expected total by at most
\[
 3\delta j+K+1+K_\delta .
\]
If entry comes later the totals agree. Averaging over the entrance time
and adding the reduced bound proves the first part of \eqref{ind},
even when the deviation depends on $n$. On finite entry the prefix
does not affect the upper average, so \eqref{monlim} bounds the increase
by $3\delta$ in conditional expectation. With no entry the plays agree
forever. This proves the second part and completes the induction.

\paragraph{The common horizon.}
Set $F=\varnothing$ and take $a<\eps/2$. Under compliance the expectation
of the limiting reward is within $a$ of $v_i(s)$ by total variation,
since rewards lie in $[0,1]$. Bounded convergence gives the finite
compliance bound for all sufficiently large $n$, uniformly over the
finitely many players and starts. Increase the common cutoff until
$C_a/n\le\eps/2$. Then \eqref{ind} gives the remaining inequalities.
For rewards in the original units, take the normalized tolerance small
enough to allow for the inverse affine scaling and the unchanged total
variation bound.
\end{proof}

\subsection{Nonincreasing weights}

Let $\theta_t\ge0$ be nonincreasing with sum one. For any bounded stream
$(z_t)$, summation by parts gives
\begin{equation}\label{abel}
 \sum_{t\ge1}\theta_t z_t
   =\sum_{n\ge1} n(\theta_n-\theta_{n+1})
                         \left(\frac1n\sum_{t=1}^n z_t\right).
\end{equation}
The coefficients are probabilities and their mass on $n<N$ is
$\sum_{t<N}\theta_t-(N-1)\theta_N\le(N-1)\theta_1$.
Thus if $|r_i|\le M$, the profile of Theorem~\ref{main} has regret
at most $2\eps+2M(N-1)\theta_1$ for these weights, which may differ
across players. The same estimate on the two sides of \eqref{finite}
puts the prescribed payoff within $\eps+2M(N-1)\theta_1$ of $v_i(s)$.
This includes all sufficiently small geometric discount rates.
See also \cite[Lemma~1]{N} for the passage from averages to
nonincreasing weights.

Every average on the right of \eqref{abel} begins at date one.
A long interval beginning later has equally small individual weights,
but can require an entirely different response.

\section{The Big Match with a movable starting date}\label{bigsec}

In the zero-sum Big Match \cite{BF,R} the row player maximizes the
displayed reward and the column player minimizes it. The only live state
has the table
\[
 \begin{array}{c|cc}
     &L&R\\ \hline
 T&1^*&0^*\\
 B&0&1
 \end{array}
\]
where a starred entry pays that amount now and forever. The game starts
at date one in the live state. For any probability distribution $\theta$
on the positive integers, write $g_\theta(\sigma,\tau)$ for the expected
$\theta$-weighted reward under row and column strategies $\sigma,\tau$.
Define the regret of the profile by
\[
 \mathcal R_\theta(\sigma,\tau)=
 \max\left\{
 \sup_{\sigma'}g_\theta(\sigma',\tau)-g_\theta(\sigma,\tau),\
 g_\theta(\sigma,\tau)-\inf_{\tau'}g_\theta(\sigma,\tau')
 \right\}.
\]
The translate $\theta^{[m]}$ gives zero weight to the first $m$ dates
and weight $\theta_t$ to date $m+t$. The actions on the first $m$ dates
are observed and can cause absorption.

\begin{theorem}\label{big}
For every probability distribution $\theta$ on dates and every unbounded
set $D_0$ of nonnegative integers,
\begin{equation}\label{quarter}
 \min_{\sigma,\tau}\ \sup_{m\in D_0}
       \mathcal R_{\theta^{[m]}}(\sigma,\tau)=\tfrac14 .
\end{equation}
One profile with seven public modes before absorption has regret at most
$1/4$ for every probability distribution on dates. Under that profile
absorption occurs almost surely.
\end{theorem}

Taking $\theta$ uniform on the first $n$ dates gives \eqref{quarter}
for each fixed window length $n$. It follows that the same minimum
holds over all windows of length at least $N$, for every $N$, and over
all deterministic probability weights. Even a geometric evaluation
with a very small fixed discount rate incurs the full cost of $1/4$
when its starting date can be arbitrarily late.

\subsection{A known evaluation and an unknown shift}

For any specified weights $\omega$, the row player can secure exactly
$1/2$ in expectation against every column strategy. Let
$W_t=\sum_{j\ge t}\omega_j$. While live with $W_t>0$, play $T$ with
probability $q_t=\omega_t/(W_t+\omega_t)$, and play arbitrarily if
$W_t=0$. Value a live continuation at $W_{t+1}/2$. Against $L$ and $R$
the two expected totals from date $t$, including that continuation, are
\[
 q_t W_t+(1-q_t)W_{t+1}/2,\qquad
 (1-q_t)(\omega_t+W_{t+1}/2).
\]
Both equal $W_t/2$. Iterating the identity leaves a tail bounded by
$W_{t+1}\to0$. Fair independent columns also hold any row strategy to
$1/2$, by the same calculation.

Now fix a profile $(\sigma,\tau)$. For the translate $\theta^{[m]}$
let $U_m$ and $L_m$ be the row payoff under a best row response and a
best column response, respectively, using the supremum and infimum
in the definition of regret. We have $U_m\ge1/2$ for every $m$.
We claim that $L_m\to0$.

We adapt the obstruction to a uniform guarantee in Ziliotto
\cite[Proposition~4]{Z}. Fix the row strategy. Against independent columns
with probability $p\in(0,1)$ of $L$, let $\kappa$ be the first $T$,
possibly infinite, and denote this law by $\PP_p$. The probability of
winning absorption by date $m$ is $p\,\PP_p(\kappa\le m)\le p$,
by independence of the simultaneous draws. Fix $K$. Change the column
to $L$ on dates $m+1,\ldots,m+K$. Through the end of this interval
the likelihood ratio relative to the original law is at most $p^{-K}$.
One can continue drawing unused columns after absorption to see this
directly. In the interval a live row that keeps playing $B$ earns zero.
Thus the translated payoff against this change is at most
\begin{equation}\label{late}
 p+p^{-K}\PP_p(m<\kappa\le m+K)+\sum_{t>K}\theta_t .
\end{equation}
This bounds $L_m$ from above. As $m\to\infty$ the middle term tends
to zero for fixed $p,K$, even if $\kappa$ can be infinite. Letting
$K\to\infty$ and then $p\downarrow0$ proves the claim. Thus
\[
 \liminf_{m\to\infty}\mathcal R_{\theta^{[m]}}(\sigma,\tau)
 \ge \liminf_{m\to\infty}(U_m-L_m)/2\ge 1/4 ,
\]
since the two gains sum to $U_m-L_m$. This gives the lower bound on
every unbounded set of translates.

\subsection{A profile for every date}

The lower bound suggests aiming for a prescribed reward close to $1/4$
at late dates. The rate of approach is constrained.
If the gains at every single date are at most $1/4$ and the expected
reward at date $t$ is $1/4+c_t$, then
\begin{equation}\label{budget}
 0\le c_t\le\PP_{\sigma,\,\mathrm{all}\ R}(\kappa=t).
\end{equation}
Indeed, the row player can secure $1/2$ at the specified date. The
column player can use $R$ until that date and then $L$, leaving the row
player only the probability of first stopping at $t$. In particular
$\sum_t c_t\le1$. We will choose a summable excess $c_t$ that also
covers the row player's advantage over $1/2$ against the prescribed
columns.

The following table specifies behavior at every live history. Start
in mode $\mathrm A$. The players draw independently with the indicated
probabilities. If the row plays $B$, the last two columns specify the
next mode. In particular, if the row fails to stop when instructed to do so,
the next mode is $\mathrm G$.
\begin{equation}\label{modes}
 \renewcommand{\arraystretch}{1.12}
 \begin{array}{c|cc|cc}
 \text{Mode}&\PP(T)&\PP(L)&(B,L)&(B,R)\\ \hline
 \mathrm A&3/8&1/6&\mathrm E&\mathrm R\\
 \mathrm R&1/8&1/2&\mathrm F&\mathrm G\\
 \mathrm E&1&1/20&\mathrm G&\mathrm G\\
 \mathrm F&0&1/2&\mathrm L&\mathrm F\\
 \mathrm L&0&1/2&\mathrm H&\mathrm F\\
 \mathrm H&1&11/70&\mathrm G&\mathrm G\\
 \mathrm G&3/16&1/2&\mathrm G&\mathrm G
 \end{array}
\end{equation}

There are two occasions for a prescribed certain stop. An $L$
at date one sends a surviving play to $\mathrm E$ at date two. After the opening $RL$, the count starts afresh at date three
in $\mathrm F$. Modes $\mathrm F$ and $\mathrm L$ wait for two consecutive
$L$'s, with $\mathrm H$ reached on the date \emph{after} that pair.
Such a pair occurs almost surely under fair draws. In $\mathrm G$ the
conditional probability of stopping is always $3/16$. This proves
almost sure absorption under compliance.

Let $D$ count fair draws up to and including the first consecutive pair
$LL$. Write $a_k=\PP(D>k)$ and $h_k=\PP(D=k)$ for $k\ge0$. Splitting
according to an initial $R$ or $LR$ gives
\begin{equation}\label{pattern}
 a_0=a_1=1,\qquad a_k=\tfrac12 a_{k-1}+\tfrac14 a_{k-2}
                   \quad(k\ge2).
\end{equation}
Conditional on no pair in the first $k$ draws, the last letter is $L$
with probability at most $1/2$ for $k\ge1$, by changing that letter
to $R$. Thus $a_{k+1}\ge3a_k/4$, whence $h_k\le a_k/3$ also for
$k=0$ since $h_0=0$. Define
\begin{equation}\label{ct}
 c_1=\tfrac13,\qquad c_2=\tfrac5{64},\qquad
 c_t=\tfrac5{64}a_{t-3}\quad(t\ge3).
\end{equation}

\paragraph{The prescribed reward.}
Give live play potential $1/2$, a win potential one and a loss potential
zero. At a live date with stopping probability $q$ and column probability
$p$ of $L$, the expected drop in potential is $q(1/2-p)$.
At the opening, a switch to $B$ gains $2q(1/2-p)$ in current reward.
The entries in $\mathrm A$ make this gain exactly $1/4$ and hence
reduce the expected potential by $1/8$. The date-one reward has
expectation $7/12=1/4+c_1$. From date two on the expected current reward
equals the expected potential just after play, since the column is fair
or the row stops for certain. The expected drop at date two is
\[
 \frac58\cdot\frac16\cdot\frac9{20}=\frac3{64}.
\]
The expected potential is now $1/4+5/64$. The excess $5/64$ determines
two entries in the table. To meet \eqref{budget} with equality on date
two, the stopping probability in $\mathrm R$ must be $(5/64)/(5/8)=1/8$.
The only remaining drop occurs in $\mathrm H$, reached with probability
$(5/8)(7/8)(5/6)(1/2)$ under compliance. To remove the excess on average,
the column bias there must therefore be $12/35$, giving
$\PP(L)=1/2-12/35=11/70$. At date $t\ge3$ the expected drop is
\[
 \underbrace{\frac58\cdot\frac78}_{\text{row survives on }RL}
 \ \underbrace{\frac56\cdot\frac12}_{\text{columns }RL}
 \ h_{t-3}\left(\frac12-\frac{11}{70}\right)
       =\frac5{64}h_{t-3}.
\]
Summing gives expected reward $1/4+c_t$ at every date.

\paragraph{A row deviation.}
Against the prescribed columns the potential is a supermartingale for
every row strategy, since $p\le1/2$ in every mode. On a live date the
expected current reward exceeds the pre-draw potential by at most
$1/2-p$. To bound the probability of being live in a particular mode,
couple with a row that always plays $B$ up to the first stop. That row
stays live and attains the upper bound on the current reward at each
history. Hence the best row payoff at date $t$ is $1/2$ plus
\[
 \begin{cases}
  1/3 & t=1,\\
  (1/6)(9/20)=3/40 & t=2,\\
  (5/12)(12/35)h_{t-3}=h_{t-3}/7 & t\ge3 .
 \end{cases}
\]
These excesses are at most $c_t$, using $h_k\le a_k/3$ in the last
case. The gain is at most $1/4$.

\paragraph{A column deviation.}
Fix a pure column plan. On the history along which the row always plays
$B$, let $j$ be the first $L$, possibly infinite. Until and including
date $j$ the row uses precisely the stopping probabilities along an
all-$R$ past. The corresponding probabilities of a first stop at $t$
are
\[
 f_1=\frac38,\qquad f_2=\frac58\cdot\frac18=\frac5{64},\qquad
 f_t=\frac{35}{64}\frac3{16}\left(\frac{13}{16}\right)^{t-3}
 \quad(t\ge3).
\]
The choice of $3/16$ in $\mathrm G$ makes the geometric tail of
$f_t$ decay slowly enough to dominate $c_t$. Indeed, for
$\lambda=13/16$ we have $\lambda^2\ge\lambda/2+1/4$. Since
$1\le(21/16)\lambda$, induction in \eqref{pattern} from $k=0,1$ gives
$a_k\le(21/16)\lambda^k$. Thus $f_t\ge c_t$ for every $t$.

For $t<j$ the row earns one at $t$ if still live and playing $B$.
This has probability at least $f_t$ because the stopping probability
there is at most $1/2$. At a finite $j$ the row wins absorption with
probability $f_j$. Thus the expected reward at $t$ is at least
$\min_{1\le j\le t} f_j\ge c_t$, since $c_j$ is nonincreasing.
Integrating over pure plans gives the same bound for every behavioral
column strategy. The column gain is at most $1/4$.

In fact $\min_{1\le j\le t} f_j$ is the exact best-response payoff
to the row strategy at date $t$. We have $f_1>f_2$, $f_3>f_4>f_2>f_5$,
and $f_t$ decreases from date three on. For $t=1,2$ or $t\ge5$, play
$R$ until date $t$ and then $L$ to obtain $f_t$. For $t=3,4$, play $R$
once and then always $L$. The survivors of date two do not stop in
either of the next two modes, $\mathrm F$ and $\mathrm L$, leaving
exactly $f_2$.

Both datewise bounds hold against arbitrary deviations. Multiplying
them by any fixed probability weights and summing proves the upper bound
in Theorem~\ref{big}. For this profile the regret along the translates
therefore converges to $1/4$.\footnote{The accompanying
\texttt{anc/check\_big\_match.py} computes both best responses to
\eqref{modes} for individual dates by backward induction in rational
arithmetic.}

For each specified translate the value remains $1/2$. The cost in
\eqref{quarter} arises because the prescribed row strategy must decide
whether to stop without knowing which dates will count.

\end{document}